\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\definecolor{ink}{HTML}{154D60}
\usepackage[hypertexnames=false,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Yan Pei},pdftitle={Bundle-Preserving EFX Extensions for Four Agents}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newcommand{\efx}{\ensuremath{\mathrm{EFX}_0}}
\newcommand{\gain}{\mathcal{E}}
\newcommand{\ord}{\mathcal{T}}
\newcommand{\draftbreak}{\clearpage}
\begin{document}

\begin{center}
{\LARGE\bfseries\color{ink} Bundle-Preserving EFX Extensions\\[5pt] for Four Agents\par}
\vspace{5pt}
{\large Yan Pei\par}
\end{center}
\begin{abstract}
Four agents have divided indivisible goods into bundles that are envy-free up to the removal of any good (EFX). Additional goods arrive. Each agent ranks every arrival weakly below every original good. We ask whether the arrivals can all be allocated while keeping each original bundle intact, allowing bundles to change hands. For nonnegative additive valuations, we prove that an extension exists for any number of arrivals if three agents each value every arrival at most as much as any two other arrivals together. The fourth agent can attain, in a complete extension, her highest utility over all EFX partial allocations preserving the original bundles. The proof combines a lexicographic choice of allocation with a bound on the losses from exchanging new goods. We characterize the additional utility floors needed to lift a compressed allocation and show that requiring every initial utility to be preserved can reduce the designated agent's attainable value by an arbitrarily large factor.
\end{abstract}
\section{Introduction}\label{sec:intro}
Four teams have divided equipment into kits. Each team values its own kit at least as much as what would remain of any other kit after removing any one item. A shipment of accessories arrives. The kits can change hands but dismantling them would undo the work of assembly. Can the teams distribute every accessory and retain the same fairness guarantee?

Even one accessory can force a change of hands. Suppose each kit contains two items. Every team values each item in its current kit at 3 and each item in every other kit at 4. The initial division is envy-free up to any good (EFX), since $6\ge4$. An accessory worth 1 to everyone arrives. If the kits stay with their owners, a team that does not receive the accessory can remove it from the recipient's bundle and still see a kit worth $8>6$. A cyclic shift resolves the problem. Every team then holds a kit worth 8 and the accessory can go to any team.

A natural shortcut is to treat a kit as a single good. This enforces physical indivisibility but changes the fairness test. Removing the entire kit leaves none of its contents for comparison. Removing one item may leave almost all of its value. Proposition~\ref{prop:lift} identifies the four missing comparisons exactly. Section~\ref{sec:trade} shows why even a guarantee protecting all starting utilities need not deliver the designated agent's optimum.

Our question therefore has two layers. Reassignment takes place at the level of kits, while fairness is tested at the level of their constituents. We use the zero-inclusive convention, written \efx, so even a good worth zero to an observer can be removed in that observer's comparison.
\clearpage
\subsection{An unrestricted number of arrivals}
We take the existing division as given. Every agent weakly prefers each original good to each arrival. No agreement is required about the ranking of the arrivals themselves. Our main result, Theorem~\ref{thm:c1}, replaces a bound on their number with a restriction on individual value differences. For each of three agents, the most valuable arrival must be worth no more than the two least valuable arrivals combined, counting ties separately. With fewer than three arrivals the restriction is vacuous. The fourth agent need only satisfy the common boundary and the standing valuation assumptions.

The condition is useful because the fairness test itself can absorb losses. Suppose an agent would prefer another bundle if a new good $y$ in it were replaced by the unassigned good $a$. Giving her the unchanged bundle instead can leave her worse off. The loss is smaller than the difference between the values of $a$ and $y$. Every third good covers this difference. A comparison that would fail before deletion may therefore hold after any deletion. The proof identifies the comparisons for which the value of the whole target is controlled, and handles the remaining ones separately.

That argument need not work for the fourth agent. We instead choose a partial allocation that gives her first priority. If a new good remains, a system of exchanges contradicts this choice. The conclusion is stronger than existence. The fourth agent can attain her best utility over all feasible partial allocations without leaving anything unassigned (Corollary~\ref{cor:priority}). This benchmark is specific to the given initial partition.

\paragraph{A family that cannot be processed in small batches.}
For $m\ge5$, index arrivals by $j=1,\ldots,m$. Agent 1 values $j$ at $m+j-1$, agent 2 has the reverse row, and agent 3 uses agent 1's row with the last entry raised to $2m$. Agent 4 values the first at $2m$ and each $j>1$ at $m+1-j$. Give agent 1 a pair of original goods and each other agent one original good. Agent 1 values each item in the pair at $4m$ and each singleton at $2m$. Everyone else values each old good at $2m$. This starting allocation satisfies \efx. In the first three rows the maximum is at most $2m$, below the sum $2m+1$ of the smallest two entries. Agent 4 violates the condition.

Agents 1 and 3 rank the arrivals strictly increasingly, agents 2 and 4 strictly decreasingly. Every triple of agents contains both directions. Thus no nonempty proper first batch is weakly preferred to its complement by even three agents. The obstruction persists if a different agent is exempted at each step. It rules out direct successive calls to the four-good results below, even with full freedom to move existing bundles. Also, merging any two arrivals makes the merged item worth at least $2m+1$ to each of the first three agents, exceeding an old singleton. Thus grouping arrivals by addition into at most four items fails the common boundary as well.

\paragraph{Combining guarantees.}
Some instances have a common boundary between groups even though rankings conflict within each group. We give an exact test for when a sequence of groups can be handled using either our condition or the established four-good result. The test concerns the applicability of these sufficient conditions. It does not decide existence outside them.
\clearpage
\subsection{Related work and scope}\label{sec:lit}
\paragraph{Existence and extension.}
Caragiannis et al.~\cite{CK} introduced EFX. We follow the convention of Plaut and Roughgarden~\cite{PR} that includes zero-valued goods. Chaudhury, Garg and Mehlhorn~\cite{CGM} established existence for three additive agents. Subsequent results include allocations leaving at most one good unassigned for four agents~\cite{R06}, complete allocations for at most three additive valuation types~\cite{R05}, and complete allocations for four agents and at most ten goods~\cite{R03}.

Bu, He, Jin and Tao~\cite{Bu} report a general existence theorem for four agents with nonnegative additive valuations and a Lean formalization. Their result covers the empty-start specialization of our theorem. The difference for a nonempty starting allocation is the feasible set. Their main theorem asks for some complete EFX partition. We require a complete EFX partition whose restriction to the old goods equals a specified partition up to permutation. Their Section 4 studies completion with utility floors for three agents and allows redistribution of previously assigned goods. A utility floor alone does not specify which goods must stay together.

\paragraph{Extensions keeping old bundles intact.}
The AFTD project~\cite{R01} treats two universally small arrivals and guarantees that no agent loses utility. For four agents, Nara3544~\cite{Nara} reports a computer-assisted result for up to four arrivals, imposing the common boundary on only three agents and protecting all initial utilities. Yunpeng Li~\cite{LiY} states an extension theorem for up to four arrivals, any number of additive agents and weak utility improvements for all, under the common boundary for everyone. Either result covers our four-good benchmark.

The distinction matters when the arrival set is large and cannot be split into commonly ranked groups of size at most four. Our sufficient condition permits such sets. It imposes a value restriction on three agents and protects a designated agent's utility. We do not guarantee simultaneous improvements for all agents.

\paragraph{Proof strategy.}
The envy-graph rotation used below builds on the approach of Lipton et al.~\cite{LMMS}. We introduce the model and results in Sections~\ref{sec:model} and~\ref{sec:results}. Section~\ref{sec:blocks} studies successive groups. Section~\ref{sec:common} develops the path argument and Section~\ref{sec:proofone} proves the main theorem without invoking a solver.

\draftbreak

\section{Model}\label{sec:model}
Let $N=\{1,2,3,4\}$ and let $M=H\sqcup L$ be a finite set of indivisible goods. The goods in $H$ have already been allocated. The goods in $L$ arrive together. Either set may be empty. Each agent $i$ has a nonnegative additive valuation
\[
 v_i(S)=\sum_{g\in S}v_i(g),\qquad v_i(g)\in\mathbb R_{\ge 0}.
\]
We write $v_i(g)$ for the value of the singleton $\{g\}$. Throughout, we impose the common boundary
\begin{equation}\label{eq:boundary}
 v_i(x)\le v_i(h)\qquad(i\in N,\ x\in L,\ h\in H).
 \tag{A1}
\end{equation}
Ties across the boundary are allowed. Agents need not agree on rankings within either set.

\begin{definition}[Fairness]\label{def:efx}
An allocation of $D\subseteq M$ is a tuple $X=(X_i)_{i\in N}$ of pairwise disjoint subsets of $D$. It is complete on $D$ if $\bigcup_i X_i=D$. It satisfies \efx{} if
\begin{equation}\label{eq:efx}
 v_i(X_i)\ge v_i(X_j\setminus\{g\})
 \qquad(i,j\in N,\ i\ne j,\ g\in X_j).
\end{equation}
\end{definition}
Every good is eligible for removal, including a good worth zero to $i$. An empty target imposes no comparison. Equivalently, define $m_i(\varnothing)=0$ and, for nonempty $B$, set
\[
 m_i(B)=\max_{g\in B}v_i(B\setminus\{g\})=v_i(B)-\min_{g\in B}v_i(g).
\]
Then \eqref{eq:efx} requires $v_i(X_i)\ge m_i(X_j)$ for all distinct $i,j$.

\begin{definition}[Bundle-preserving extension]\label{def:extension}
Fix a complete \efx{} allocation $P=(P_k)_{k\in N}$ of $H$. An extension consists of a permutation $\pi$ of $N$ and a complete allocation $S$ of $L$ such that
\begin{equation}\label{eq:extension}
 X_i=P_{\pi(i)}\sqcup S_i\quad(i\in N)
 \qquad\text{and}\qquad X\text{ satisfies }\efx.
\end{equation}
Write $\gain(P,L)$ for the assertion that such a pair $(\pi,S)$ exists.
\end{definition}
The label $k$ records the initial owner. Even empty bundles have distinct labels. We test fairness by removing an individual good, including one inside $P_{\pi(j)}$. The definition allows reassignment of old bundles and imposes no constraint $v_i(X_i)\ge v_i(P_i)$.

\clearpage
\subsection{Exactly what compression loses}\label{sec:floor}
For each observer define a floor using only the prescribed partition:
\[
 b_i(P)=\max_{k\in N} m_i(P_k)\le v_i(P_i).
\]
The inequality follows from initial fairness and nonnegativity. The floor depends on the contents of the bundles, not on the identity of their holders.

\begin{proposition}[Lifting a compressed allocation]\label{prop:lift}
Replace each core $P_k$ by a distinct item $c_k$ worth $v_i(P_k)+K$ to observer $i$, leaving arrival values unchanged. Take $K>\max_i v_i(M)$. Every complete compressed \efx{} allocation gives each agent one core item. Its expansion $X$ satisfies \efx{} exactly when $v_i(X_i)\ge b_i(P)$ for all $i$. Conversely every bundle-preserving \efx{} extension compresses to a complete \efx{} allocation satisfying these floors in expanded values.
\end{proposition}
\begin{proof}
If one agent receives no core item, another receives at least two. Removing one leaves value at least $K$ for the first agent, more than the value of all arrivals. Thus every agent gets exactly one core item.

When the removed good is an arrival, $K$ cancels from both sides. Deleting a core item in the compressed problem is automatically safe because only arrivals remain. In the expansion, if the target contains an arrival, deleting any old good leaves at most as much as deleting that arrival by \eqref{eq:boundary}. For a bare core the worst residual is $m_i(P_k)$, covered by the floor. This proves sufficiency.

For necessity, expanded fairness against another agent's bundle bounds the residual after removing any old good. Dropping any attachments only lowers that residual. For the observer's own core use nonnegativity, and for an empty core use zero. Taking the maximum gives the floor. The same cancellation and automatic core-item comparisons prove the converse.
\end{proof}

Thus the four-agent existence result of Bu et al.~\cite{Bu} supplies a compressed solution with the correct number of cores. The additional issue is satisfying the four floors simultaneously. If each initial core contains at most one good, every floor is zero and this reduction already proves existence without \eqref{eq:triangle}. In general, Appendix~\ref{app:compression} shows why an arbitrary compressed solution can fail. The priority objective is separate even when all floors vanish.

\paragraph{Comparison with structured completion.}
The Solved Conjectures notes~\cite{Line} also study utility-preserving completion, including valuations on a line and an ordered interpolation condition. The five arrival columns of Section~\ref{sec:trade} alone preclude both tests. The minor on rows $1,2,3$ and columns $1,2,5$ has determinant $-14$, ruling out a line after positive row scaling. For agents $1,2,4$, the value differences for
\[
 x_4-x_5,\qquad (x_1+x_5)-(x_2+x_3),\qquad (x_4+x_5)-x_1
\]
are respectively $(-1,1,1)$, $(1,-1,4)$ and $(12,2,-7)$ in that agent order. Whichever of the three agents is placed between the others strictly disagrees with both endpoints on one comparison. Inserting auxiliary observers cannot restore interpolation. These checks exclude direct application to this profile, without excluding a transformation of it.

\draftbreak

\section{Extension and the value of priority}\label{sec:results}
For $B\subseteq L$, let $\ord(B)$ contain exactly the agents $i$ satisfying
\begin{equation}\label{eq:triangle}
 v_i(x)\le v_i(y)+v_i(z)
 \quad\text{for every ordered triple of distinct }x,y,z\in B.
 \tag{A2}
\end{equation}
If $|B|<3$, then $\ord(B)=N$. For $b=|B|\ge3$, list agent $i$'s values in increasing order $a_{i,1}\le\cdots\le a_{i,b}$, counting ties separately. Then
\[
 i\in\ord(B)\quad\Longleftrightarrow\quad a_{i,b}\le a_{i,1}+a_{i,2}.
\]
Necessity follows by choosing three distinct positions $b,1,2$. For sufficiency, every pair of distinct goods has total value at least $a_{i,1}+a_{i,2}$.

\begin{theorem}[One exceptional agent]\label{thm:c1}
Under \eqref{eq:boundary}, if $|\ord(L)|\ge3$, then $\gain(P,L)$ holds for every complete \efx{} allocation $P$ of $H$, for any finite number of new goods.
\end{theorem}
One can fix $e\in N$ with $N\setminus\{e\}\subseteq\ord(L)$ before considering any triples. The same $e$ works throughout $L$. Agent $e$ remains subject to additivity, nonnegativity and \eqref{eq:boundary}. The other agents need not share a valuation.

\paragraph{The empty starting point.}
The following specialization is subsumed by the general four-agent theorem of Bu et al.~\cite{Bu}. We record it to clarify the quantifiers.
\begin{corollary}[Existence without an initial endowment]\label{cor:empty}
For four nonnegative additive valuations on $M$, a complete \efx{} allocation exists if at least three agents satisfy \eqref{eq:triangle} on $M$.
\end{corollary}
\begin{proof}
Set $H=\varnothing$ and $L=M$. The four labelled empty bundles form a complete \efx{} allocation of $H$. Apply Theorem~\ref{thm:c1}.
\end{proof}

\begin{corollary}[A twofold bound]\label{cor:spread}
Under \eqref{eq:boundary}, suppose $L\ne\varnothing$ and at least three agents each satisfy
\[
 \max_{x\in L}v_i(x)\le 2\min_{x\in L}v_i(x).
\]
Then $\gain(P,L)$ holds for every complete \efx{} allocation $P$ of $H$.
\end{corollary}
\begin{proof}
For each such agent, any two distinct goods in $L$ together are worth at least the maximum singleton value in $L$. Apply Theorem~\ref{thm:c1}.
\end{proof}
The bound is sufficient. The values $(1,2,3)$ satisfy \eqref{eq:triangle} but violate the bound.

\begin{proposition}[Four-good benchmark, special case of \cite{Nara,LiY}]\label{thm:four}
Under \eqref{eq:boundary}, if $|L|\le4$, then $\gain(P,L)$ holds for every complete \efx{} allocation $P$ of $H$, without any restriction of the form \eqref{eq:triangle}.
\end{proposition}
\begin{proof}For one to four arrivals, specialize the extension theorem of Yunpeng Li~\cite{LiY} to four agents and omit its additional utility guarantees. For zero arrivals keep the original allocation.\end{proof}

\clearpage
\subsection{What the priority order protects}\label{sec:priority}
An extension can protect a specified agent even when no individual utility constraint is imposed in Definition~\ref{def:extension}. For fixed $P$ let $\mathcal F(P,L)$ consist of all partial \efx{} allocations that retain one original core per agent under a permutation and leave only new goods unassigned. Write $\mathcal C(P,L)$ for its complete members. Both sets refer to the same labelled initial partition.

\begin{corollary}[Priority guarantee]\label{cor:priority}
Suppose \eqref{eq:boundary} holds and fix $e$ such that $N\setminus\{e\}\subseteq\ord(L)$. Then some $X^*\in\mathcal C(P,L)$ satisfies
\[
 v_e(X^*_e)=\max_{Y\in\mathcal F(P,L)}v_e(Y_e)\ \ge\ v_e(P_e).
\]
Moreover, $X^*$ can be chosen so that no $Y\in\mathcal F(P,L)$ makes all agents weakly better off and at least one agent strictly better off relative to $X^*$.
\end{corollary}
\begin{proof}
Order the agents with $e$ first and select the lexicographic maximizer in Section~\ref{sec:common}, breaking utility ties by the number of assigned goods. The proof in Section~\ref{sec:proofone} shows that this very maximizer assigns every good. Its first coordinate is maximal over the entire partial feasible set, which includes the starting allocation. A weak improvement for everyone with a strict improvement for someone would increase the first utility coordinate at which the vectors differ. This contradicts lexicographic maximality.
\end{proof}

The comparison is with all feasible partial allocations that keep the same cores, including ones assigning none of the arrivals. It does not compare $X^*$ with allocations that split a core or violate fairness. If all four agents satisfy \eqref{eq:triangle}, any one of them can be designated in advance. Changing the designation can change the allocation. For example, give each agent one original item and let a single new item arrive, with every item worth 1 to everyone. Each agent can attain 2 by receiving the arrival, but only one agent can do so at a time. All four can still retain their initial utilities. Thus attaining individual maxima and protecting initial utilities are distinct requirements.

\paragraph{Role of the four-good benchmark.}
We invoke Proposition~\ref{thm:four} for small groups even when fewer than three agents satisfy \eqref{eq:triangle}. Neither Theorem~\ref{thm:c1} nor Corollary~\ref{cor:priority} depends on this benchmark.
\clearpage
\subsection{Priority and initial utilities can diverge}\label{sec:trade}
Call a complete extension individually rational (IR) if $v_i(X_i)\ge v_i(P_i)$ for all $i$. A guarantee of IR does not specify how well a designated agent can do, even relative to the best \emph{partial} allocation.

\begin{proposition}[A gap between two objectives]\label{prop:trade}
For every $\varepsilon>0$, there is an instance of Theorem~\ref{thm:c1} with strictly positive values and five arrivals that admits an IR extension, yet every IR extension gives the exceptional agent less than $\varepsilon$ times her maximum over $\mathcal F(P,L)$.
\end{proposition}
\begin{proof}
Initially agents hold cores $A,B,C,D$ in this order. Core $A$ is one good worth $K>\max\{86,70/\varepsilon\}$ to everyone. Each other core contains two goods worth 25 each to everyone. The initial allocation satisfies \efx. Arrival values are
\[
\begin{array}{c|rrrrr}
 &x_1&x_2&x_3&x_4&x_5\\ \hline
1&5&6&7&8&9\\
2&9&8&7&6&5\\
3&5&6&7&8&10\\
4&10&4&3&2&1
\end{array}
\]
The first three rows satisfy \eqref{eq:triangle}, the fourth does not, and \eqref{eq:boundary} holds. The arrival totals are $(35,35,36,20)$, so any agent without $A$ receives at most $50+36=86$ in a core-preserving allocation. Hence $A$ must be bare in every fair partial allocation. Otherwise a different agent could remove an attachment and still see at least $K$.

Give the cores in order $(D,B,C,A)$ and assign the five arrivals to agents $(1,1,2,2,3)$ respectively. Agent 4 gets $K$, the maximum possible. Among agents 1 through 3, the values of their own attachments are $(11,13,10)$ and the largest residual attachment values on the other two bundles are $(8,9,8)$. The common 50 cancels. Core deletions are covered by (A1), and agent 4 envies nobody.

Alternatively keep the cores in place and assign arrivals to $(2,3,4,3,4)$. Agents 2 through 4 now value their own attachments at $(9,14,4)$ and the largest residual attachments on the other two bundles at $(8,10,4)$. This extension is IR. Every IR extension must leave $A$ with agent 1, so agent 4 gets at most $50+20=70<\varepsilon K$.
\end{proof}

The gap comes from competing claims to a valuable original item. It does not rule out IR itself. The same five arrival rankings also preclude a common two-block cut for any three observers, as shown in Section~\ref{sec:intro}.

\draftbreak

\section{Extensions in successive groups}\label{sec:blocks}
Consider a market in which agents disagree over the ranking of some goods but agree that these goods all outrank another group. Once the first group has been allocated, its goods can be treated as part of the existing bundles for the next extension.

\begin{definition}[Ranking conflicts]\label{def:conflict}
The conflict graph on $L$ has an edge between distinct $x,y$ precisely when some $i,j\in N$ satisfy
\[
 v_i(x)>v_i(y)\quad\text{and}\quad v_j(x)<v_j(y).
\]
A nonempty set $B\subseteq L$ is admissible if $|B|\le4$ or $|\ord(B)|\ge3$.
An ordered partition $(B_1,\ldots,B_t)$ of $L$ respects the rankings if
\begin{equation}\label{eq:order}
 v_i(x)\ge v_i(y)\qquad
 (i\in N,\ r<s,\ x\in B_r,\ y\in B_s).
\end{equation}
The empty partition is allowed when $L=\varnothing$.
\end{definition}

\begin{lemma}[Recognizing admissible partitions]\label{lem:components}
There exists a partition into admissible groups satisfying \eqref{eq:order} if and only if every connected component of the conflict graph is admissible.
\end{lemma}
\begin{proof}
An edge cannot cross two groups in a partition respecting the rankings. Hence every component lies in a single group. Admissibility passes to nonempty subsets, proving necessity.

For sufficiency, write $x\succeq y$ when $v_i(x)\ge v_i(y)$ for every $i$. Goods in different components are comparable. Fix $z$ outside a component $C$. If $x,y$ are adjacent in $C$, neither $x\succeq z\succeq y$ nor $y\succeq z\succeq x$ can hold, since transitivity would make $x,y$ comparable. Thus both endpoints lie on the same side of $z$, and neither has the same value vector as $z$.

Along paths this comparison is uniform throughout $C$ whenever $C$ contains an edge. Applying the same argument to the other component gives a uniform direction for every pair of components. Equal vectors across components occur only for singleton components.

Choose one representative per component. Sort their four-dimensional value vectors in descending lexicographic order, breaking exact ties arbitrarily. For comparable vectors this order respects coordinatewise dominance, so the resulting component order satisfies \eqref{eq:order}. Each component is admissible by hypothesis.
\end{proof}

\paragraph{Recognition cost.}
For four agents, comparing all pairs and traversing the graph takes $O(|L|^2)$ operations. Sorting representatives and checking the two smallest and largest entries in each row of each component fit within the same bound. This counts elementary comparisons and arithmetic operations for the partition test only. No running time for finding an \efx{} extension follows.

\draftbreak

\begin{corollary}[Componentwise extension]\label{cor:joint}
Under \eqref{eq:boundary}, if every component of the conflict graph on $L$ is admissible, then $\gain(P,L)$ holds for every complete \efx{} allocation $P$ of $H$. The exceptional agent may vary across components.
\end{corollary}
\begin{proof}
Use the ordered components $B_1,\ldots,B_t$ from Lemma~\ref{lem:components}. Let $D_0=H$, $P^0=P$ and $D_r=D_{r-1}\sqcup B_r$. At step $r$, every agent weakly prefers every good in $D_{r-1}$ to each good in $B_r$, by \eqref{eq:boundary} for $H$ and \eqref{eq:order} for earlier groups.

Apply Proposition~\ref{thm:four} if $|B_r|\le4$ and Theorem~\ref{thm:c1} otherwise, starting from $P^{r-1}$. This gives a complete \efx{} allocation $P^r$ of $D_r$ and a permutation $\pi_r$ such that
\[
 P_i^r=P_{\pi_r(i)}^{r-1}\sqcup S_i^r,
\]
where $S^r$ allocates $B_r$ completely. The original label held by $i$ at the end is $(\pi_1\circ\cdots\circ\pi_t)(i)$. Thus each original label occurs exactly once. Taking $S_i=P_i^t\cap L$ gives \eqref{eq:extension}. For $t=0$ use the identity permutation.
\end{proof}

If a single $e$ is eligible for priority in every group larger than four, one can preserve $e$'s initial utility throughout. Use Corollary~\ref{cor:priority} for those groups and the utility-preserving version of the four-good result in \cite{LiY} for smaller groups. Induction gives the claim. This argument protects a utility floor across stages, without asserting global maximization over all partial allocations of the combined set.

\subsection*{An instance using both guarantees}
There are eight original goods, each worth $60$ to everyone. Give each agent two. This starting allocation is envy-free. The nine new goods have the following values.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{c|rrrrr|rrrr}
\hline
Agent & \multicolumn{5}{c|}{Group $B_1$} & \multicolumn{4}{c}{Group $B_2$}\\
 & $x_1$&$x_2$&$x_3$&$x_4$&$x_5$&$y_1$&$y_2$&$y_3$&$y_4$\\ \hline
1&10&11&12&13&14&1&2&3&7\\
2&14&13&12&11&10&7&3&2&1\\
3&11&12&13&14&10&1&2&3&7\\
4&50&10&10&10&10&7&3&2&1\\ \hline
\end{tabular}
\end{center}
Agents 1 and 2 rank the goods in opposite orders within each group. Across groups everyone prefers each $x$ to each $y$. The two groups are therefore exactly the connected components.

In $B_1$, agents 1 through 3 satisfy $14\le10+11$, while agent 4 has $50>10+10$. In $B_2$, every agent has $7>1+2$. Theorem~\ref{thm:c1} applies to the first group and Proposition~\ref{thm:four} to the second. Neither guarantee applies directly to the entire set of nine new goods.

For a direct check, keep all old bundles in place. Assign $x_1,\ldots,x_5$ to agents $(4,2,1,3,1)$ respectively, then assign $y_1,\ldots,y_4$ to $(2,2,2,3)$. The minimum of $v_i(X_i)-v_i(X_j\setminus\{g\})$ over all comparisons in \eqref{eq:efx} is $60$ initially, $1$ after the first group and $4$ after the second. This instance needs no reassignment, although the general statements allow it.

\paragraph{Scope.}
Failure of the component test rules out this particular partition strategy. It does not imply that an extension is impossible.

\draftbreak

\section{Extremal allocations and paths}\label{sec:common}
To prove Theorem~\ref{thm:c1}, we first choose an extremal allocation and identify paths along which bundles can move. Section~\ref{sec:proofone} controls the losses incurred when several paths compete for the same arrival.

Write $B-g+h$ for removing $g$ and adding $h$. A \emph{core} is one labelled initial bundle. Consider partial \efx{} allocations $X$ in which each agent holds one core, each label occurs once and only goods in $L$ may remain unassigned. Fix an order of the agents. For Theorem~\ref{thm:c1} put $e$ first. Maximize lexicographically the four utilities in that order, breaking ties by the number of assigned goods. The initial allocation is feasible and there are finitely many choices. Role names below never change this order.

Suppose $a\in L$ remains unassigned. Put $V_i=v_i(X_i)$. Call $B$ safe for $i$ if $m_i(B)\le V_i$, and desired by $i$ if $v_i(B)>V_i$. A recipient need not test her own bundle. A recipient losing utility must test other bundles against her \emph{new} utility. Every displayed reassignment leaves unmentioned agents in place and returns unused new goods to the pool.

\begin{lemma}[Sources and paths]\label{lem:path}
Draw $i\to j$ when $v_i(X_j)>V_i$. This graph is acyclic. Every vertex is reachable from a source, allowing paths of length zero. For each source $r$, every agent $i$ satisfies $v_i(X_r)\le V_i$, and $X_r$ contains a new good $y$ such that $X_r-y+a$ is desired by someone.
\end{lemma}
\begin{proof}
Rotating bundles on a directed cycle improves its members and preserves all comparisons, contradicting maximality. The reachability and value bounds follow from acyclicity and zero indegree. If adding $a$ to $X_r$ worked, all utilities would weakly increase and the count would increase. A violation must delete a good other than $a$. Deleting a core good cannot produce one by \eqref{eq:boundary}. This proves the claim.
\end{proof}

On a directed path from a source, give each nonterminal vertex the next bundle on the path. Each strictly improves. The terminal can take a desired bundle formed with a released core if that bundle is safe for all other agents. The other old bundles remain safe, including an agent's own former bundle by nonnegativity. On disjoint paths use each released core once and draw attachments only from the released source bundles and pool, without duplication. If some terminals lose utility, we check their comparisons separately.

\begin{lemma}[Shortest cycle]\label{lem:cycle}
For each source $r$ choose an offer $A_r$ desired by at least one agent. It keeps the labelled core of $X_r$ and uses only attachments from $(X_r\cap L)\cup\{a\}$. Require either safety for everyone or a single desirer with safety for everyone else. Draw $p\Rightarrow r$ between sources if $p$ reaches a desirer of $A_r$. There is a shortest directed cycle of length at least two. Choose a witnessing path for each of its edges. These paths are disjoint and no vertex on one reaches a vertex on another. Each terminal values every covered old bundle and every other cycle offer at most at its old utility.
\end{lemma}
\begin{proof}
Each source has an incoming edge. A loop frees exactly the required core and attachments, so it gives a strict improvement by the path operation with the source's own offer. If a path from $p$ reaches another path from $p'$, then $p$ reaches the latter's terminal, giving an edge to the successor of $p'$. This skips at least one cycle edge or gives a loop. The same shortcut excludes a terminal desiring another cycle offer. Envy of a predecessor on its own path would close an original directed cycle.
\end{proof}

\section{Proof of Theorem~\ref{thm:c1}}\label{sec:proofone}
An agent other than $e$ is called ordinary. Within a comparison we suppress the observer's subscript when clear. A single letter for a good in a value expression denotes its singleton value.

\begin{lemma}[Exchange bounds]\label{lem:loss}
For an ordinary observer and distinct new goods $b,c$ with $b\in Y$, $c\notin Y$,
\[
 m(Y-b+c)\le v(Y),\qquad v(Y-b-d+c)\le v(Y)\quad(d\in Y-b).
\]
If $\lambda=v(b)-v(c)\ge0$, every good except $c$ is worth at least $\lambda$. For any observer, $m(Z)\le V$ implies
\[
 m(Z-g)\le\max\{0,V-v(g)\}\qquad(g\in Z).
\]
\end{lemma}
\begin{proof}
For a new good $c$ and distinct other goods $b,d$, $v(c)\le v(b)+v(d)$ by \eqref{eq:triangle} or, if either is old, by \eqref{eq:boundary}. Apply this to a deletion other than $c$, and interchange the roles of $b,c$ for the loss bound. The good $b$ itself meets the bound by nonnegativity. For the last assertion delete any remaining good first and then subtract $v(g)$. The empty remainder has deletion value zero.
\end{proof}

\paragraph{Offers.}
For each source $r$ choose $y_r$ as in Lemma~\ref{lem:path}, giving priority to a choice desired by $r$ itself if possible. The single replacement $X_r-y_r+a$ is safe for ordinary observers by Lemma~\ref{lem:loss}. If safe for $e$ as well, use it as $A_r$. Otherwise remove a witness $h$ so that $A_r=X_r-y_r-h+a$ is desired by $e$. Neither $a$ nor a core good can witness this violation, by the source bound and \eqref{eq:boundary}. Only $e$ can desire this double deletion, by Lemma~\ref{lem:loss}. It need not be safe for $e$.

Apply Lemma~\ref{lem:cycle}. Its edges record demands only. In a simultaneous exchange at most one recipient can use $a$. For every single offer, the priority rule and absence of loops imply
\begin{equation}\label{eq:own}
 v_r(d)\ge v_r(a)\qquad(d\in X_r\cap L).
\end{equation}
Indeed a better swap for $r$ would have been chosen and would either give a loop or cause a double deletion.

\paragraph{Terminal protection.}
An ordinary terminal $k$ desiring $A_r$ necessarily targets a single offer. Define
\begin{equation}\label{eq:delta}
 \delta_k=v_k(a)-v_k(y_r)>0,\qquad v_k(X_r)>V_k-\delta_k.
\end{equation}
If $k$ receives at least $v_k(X_r)$, any bundle worth at most $V_k$ and missing $y_r$ passes the deletion test, by Lemma~\ref{lem:loss}. So does an old outside bundle trimmed by a good other than $y_r$. This argument also covers an empty comparison bundle.

\paragraph{Four covered vertices.}
Shift along the paths. Give the actual offer to one terminal, choosing $e$ if it is a terminal. Give every other terminal its target's unchanged source bundle. All possible losers are ordinary terminals. Every other bundle they face misses their released good and has value at most their old utility by Lemma~\ref{lem:cycle}. Thus \eqref{eq:delta} protects them. Agent $e$ improves strictly, either on the path or at its end. This contradicts the priority of $e$.

\paragraph{Two covered vertices.}
Two sources directly desire each other's offers. If both are single, one can replace $a$ in the target offer by the recipient's own released good, preserving strict improvement by \eqref{eq:own}. For an edge $p\Rightarrow r$ such a replacement is unsafe for $e$ only if $v_e(y_p)>v_e(y_r)$, by the source bound. Both directions cannot be unsafe. Use a safe replacement and the other actual offer. If a target is double, its recipient is $e$ and the other target is single. Substitute $e$'s own released good for $a$ in the double offer and give the other agent the single offer. Ordinary observers are protected by Lemma~\ref{lem:loss}. Both recipients improve.

\paragraph{Three covered vertices.}
There are either three one-vertex paths or two paths of sizes two and one. Call the remaining agent $u$ and put $U=X_u$. In the constructions below upper-case letters denote the corresponding old bundles. The displayed tuples are in the stated agent order. All reassigned bundles retain exactly one core. All explicit exchanges remove only new goods. Comparisons with bare cores still test every original good.

\subsection{Three direct requests}\label{sec:direct}
\paragraph{The exceptional agent is outside.}
Write the cycle $1\Rightarrow2\Rightarrow3\Rightarrow1$, so $u=e$. All offers are single. Call $p\Rightarrow r$ unsafe if $m_e(X_r-y_r+y_p)>V_e$. As in the two-vertex case, strict descent in $e$'s values precludes three unsafe edges. With at most one, use $a$ on that edge (or any one if none) and each other recipient's released good on its edge. All three improve by \eqref{eq:own}.

For two unsafe edges name them $1\Rightarrow2$ and $2\Rightarrow3$. Their witnesses yield
\[
 B_2=X_2-y_2-h_2+y_1,\quad B_3=X_3-y_3-h_3+y_2,
 \qquad C_1=X_1-y_1+y_3 .
\]
Each $h_r$ is new by \eqref{eq:boundary}. Agent $e$ desires both $B_r$, and each is worth at most $X_r$ to ordinary observers. The edge producing $C_1$ is safe. Use the first applicable row in order $(1,2,3,e)$.
\[
\begin{array}{l|cccc}
 1\to e & U&A_3&C_1&B_2\\
 2\to e & A_2&U&C_1&B_3\\
 3\to e & X_1&A_2&U&B_3
\end{array}
\]
In the first two rows all improve. In the third, agent 2 has no outgoing envy edge and loses $v_2(y_2)-v_2(a)$. Every other bundle is worth at most $V_2$ and misses $a$, so Lemma~\ref{lem:loss} applies. Agent $e$ improves in all three rows. In particular $C_1$ uses the safe direction $3\Rightarrow1$, and $B_2,B_3$ are used only by $e$. If none applies, leave $U$ in place, give the highest-priority ordinary agent its desired offer and give the others their target source bundles. They envy no old bundle, so \eqref{eq:delta} applies. This improves the first changed priority.

\paragraph{The exceptional agent is on the cycle.}
Write $i\Rightarrow j\Rightarrow e\Rightarrow i$, with old bundles $(I,J,E,U)$ and
\[
 A_j=J-y+a,\qquad A_e=E-b+a,\qquad A_i=I-R+a,
\]
where $R$ contains one or two new goods. First try
$(A_j,E-b+y,I-R+b,U)$. All three cycle members improve by their demands and \eqref{eq:own}. Ordinary observers are protected by Lemma~\ref{lem:loss}. Only $e$'s comparison with $E-b+y$ can fail. Failure yields a new $h$ such that $B=E-b-h+y$ is desired by $e$ and worth at most $E$ to ordinary observers.

For $j$ define $\beta=v_j(y)-v_j(a)\ge0$ and $W=V_j-\beta=v_j(A_j)$. At utility $W$ or higher, $j$ can face $I,J,E,B$ since they are worth at most $V_j$ and miss $a$. Also $m_j(A_j)\le W$. For $A_i$, fix $r\in R$. Deleting $a$ costs at least $\beta$ from $I$ through the removal of $r$. For any remaining $d\ne a$, $v_j(r)+v_j(d)\ge v_j(y)$, so deleting $d$ also gives at most $W$.

If $m_j(U)\le W$, use $(I,A_j,B,U)$. Otherwise, if $U$ has new goods, let $D=U-g$ for a new good of minimum value to $j$ among those in $U$. Then $v_j(D)=m_j(U)>W$ by \eqref{eq:boundary}. If $U$ is a bare core, set $D=U$, still worth more than $W$ to $j$.

Let $u$ choose a maximizing entry in the first column below, omitting the first row for a bare core. Ties can be broken arbitrarily.
\[
\begin{array}{c|cccc}
 \text{choice}&i&j&e&u\\ \hline
 D&I&A_j&B&D\\
 I&A_j&D&B&I\\
 E&J&D&A_i&E\\
 A_j&I&D&B&A_j
\end{array}
\]
Agent $e$ improves and faces only safe bundles. In the first row $m_j(D)\le W$ by Lemma~\ref{lem:loss} since $v_j(g)\ge\beta$. Elsewhere $j$ receives $D$. Only the third row may hurt $i$. In that row $u$ takes $E$ and $e$ takes the actual offer $A_i$, so neither bundle uses $y$. There $E,A_i$ are worth at most $V_i$ and miss $y$, and a trimmed $D$ is safe by \eqref{eq:delta}. For $u$, use
\[
 m_u(J)\le v_u(A_j),\qquad m_u(A_i)\le v_u(I),\qquad v_u(B)\le v_u(E).
\]
The first inequality follows by deleting $y$ or using $v_u(y)\le v_u(a)+v_u(d)$ for a different deletion $d$. These bounds and the maximizing choice suffice except for a bare $U$.

\paragraph{Recovering a bare core's label.}
Write $H(Y)=Y\cap H$. Initial fairness gives $v_k(P_k)\ge m_k(U)$ for each $k$, including the initial owner by nonnegativity. Since $m_j(U)>W$, neither $H(I)$ nor $H(E)$ can be $P_j$ as each bundle contains a new good worth at least $\beta$ to $j$. Also $v_j(H(J))\le V_j-v_j(y)\le W$. Thus $P_j$ has the label of $U$. This inference is about the original label, not the present holder.

For $i$, the initial core is therefore in $I,J$ or $E$. The cores of $I,E$ are worth at most $V_i-\delta_i$ since each has an attachment different from $y$. The core of $J$ is worth at most $v_i(J)$. Hence $m_i(U)\le v_i(J)$, as needed in row three. The initial core of $u$ is contained in $I,A_j$ or $E$, so the maximizing choice covers $m_u(U)$ as well.

\subsection{One path with two vertices}\label{sec:pathcase}
Write the old allocation as $(S,Q,T,U)$ in order $(s,q,t,u)$. We have $s\to q$, with $q$ desiring $A_t$ and $t$ desiring $A_s$. Put
\[
 A_s=S-R_s+a,\qquad A_t=T-R_t+a .
\]
Write $R_s=\{x\}$ or $R_t=\{y\}$ when single. The terminals $q,t$ envy no covered old bundle, and neither desires the other's offer. Every tuple below uses the order just specified.

\paragraph{Case $e=t$.}
Here $A_t$ is single. Use $(Q,A_t,S-R_s+y,U)$. The first three improve since $t$ values $y$ at least as much as $a$ by \eqref{eq:own}. The modified third bundle goes to $e$ and is safe for ordinary agents.

\paragraph{Case $e=u$.}
Both offers are single. Try $(Q,A_t,S-x+y,U)$. Again the first three improve. Only $e$'s comparison with the third bundle can fail. In that case $C=S-x-h+y$ is desired by $e$ for a new $h$ and is worth at most $S$ to ordinary agents. If $t\to e$, use $(Q,A_t,U,C)$. Otherwise if $q\to e$, use $(Q,U,A_t,C)$. In this second tuple $t$ envies no old bundle and loses $v_t(y)-v_t(a)$, with $a$ in its own bundle. Lemma~\ref{lem:loss} protects $t$. If neither edge exists, choose between
\begin{equation}\label{eq:trials}
 (Q,A_t,S,U)\qquad\text{and}\qquad(Q,T,A_s,U)
\end{equation}
to improve the earlier of $q,t$. The other is protected by \eqref{eq:delta} since neither envies $U$. Agent $s$ improves and $e$ is unchanged.

\paragraph{Case $e=s$.}
Both offers are single. In \eqref{eq:trials}, $s$ improves and the only possible failures are the losing terminal's comparisons with $U$, by \eqref{eq:delta}. Thus
\[
 m_t(U)>v_t(S)>V_t-\delta_t,\qquad
 m_q(U)>v_q(T)>V_q-\delta_q .
\]
These strict inequalities require that $U$ be nonempty. Each good of $U$ covers the relevant $\delta$, so $q,t$ both envy $u$. Agent $u$ cannot envy $q$ or desire $A_t$, since $t$ would then reach a desirer of its own offer. Also $u$ cannot desire $A_s$, since $s\to q\to u$ would give a loop at $s$. It cannot envy either source.

Try $(Q,A_t,S-x+y,U)$. Only $s$ can object to the third bundle. Hence there is a new $h$ such that $B=S-x-h+y$ has $v_s(B)>v_s(Q)>V_s$ and $v_k(B)\le v_k(S)$ for ordinary $k$.

If $U$ has an attachment, let $D=U-g$ for a least-valued attachment $g$ from $t$'s viewpoint. Otherwise let $D=U$. Thus $v_t(D)\ge m_t(U)>v_t(S)$. Let $u$ maximize the first column, omitting the last row for bare $U$.
\[
\begin{array}{c|cccc}
\text{choice}&s&q&t&u\\ \hline
 S&Q&A_t&D&S\\
 Q&B&A_t&D&Q\\
 A_t&B&Q&D&A_t\\
 D&Q&A_t&S&D
\end{array}
\]
Agent $s$ improves and faces safe bundles. Agent $q$ does not lose and $m_q(A_t)\le v_q(T)\le V_q$. For $t$, the bundles $Q,A_t$ miss $x$ and are worth at most $V_t$. Use \eqref{eq:delta} for them and for trimmed $D$ in the last row. Both $B,S$ are worth at most $v_t(D)$. Agent $u$ is protected by the maximizing choice and $v_u(B)\le v_u(S)$ unless the comparison is with bare $U$.

For bare $U$, initial fairness forces $v_t(P_t)>v_t(S)$. This excludes $H(S)$ and also $H(T)$ since $v_t(y)\ge\delta_t$. Similarly $v_q(P_q)>v_q(T)$ excludes $H(T)$ and $H(S)$ since $v_q(x)\ge\delta_q$. Thus $q,t$ initially held the two labels now in $Q,U$. The initial core of $u$ lies in $S$ or $A_t$, giving the missing bound on $m_u(U)$.

\paragraph{Case $e=q$.}
Now $A_s=S-x+a$ and write $F=A_t=T-R+a$. If some $z\in R$ has $v_t(z)\ge v_t(a)$, use $(Q,F,S-x+z,U)$. The first three improve. Since $e$ desires $F$ and $T$ is a source bundle, $v_e(z)<v_e(a)$. Thus $v_e(S-x+z)\le v_e(A_s)\le V_e$. Ordinary agents use Lemma~\ref{lem:loss}.

Otherwise \eqref{eq:own} rules out a single offer, so $R=\{y,h\}$. Both goods are worth less than $a$ to $t$, and $v_e(y)+v_e(h)<v_e(a)$. Name them so $v_s(y)\ge v_s(h)$. Try $(Q,F,S,U)$. Only $t$ can fail, against $U$, since $v_t(F)\le v_t(T)\le V_t$ and $F$ misses $x$. Thus $m_t(U)>v_t(S)>V_t-\delta_t$. In particular $U$ is nonempty. Adding back a minimizing deletion, worth at least $\delta_t$, gives $t\to u$. If $u$ envied $q$, source $t$ would reach $q$, a desirer of $A_t$, giving a loop. Likewise $u$ cannot desire $F$ because $t\to u$. Define $D$ as in the preceding case, using $t$'s values. Then $v_t(D)>v_t(S)$.

\emph{First addition.}
For every new $d\in S$ we have $v_e(S-d+a)\le V_e$. Otherwise rotate $s\to q$ and give $e$ that swap, which is safe for ordinary observers. Since $v_e(h)<v_e(a)$, this proves $m_e(S+h)\le V_e$, using \eqref{eq:boundary} for core deletions. Moreover $t$ desires $S+h$ by $v_t(a)\le v_t(x)+v_t(h)$.

If $m_u(S+h)>V_u$, take a new witness $d\in S$ and use $(Q,F,D,S-d+h)$. Agents $s,e,u$ improve. For $t$ use \eqref{eq:delta} against $Q,F$ and $m_t(S-d+h)\le v_t(S)$ against the last bundle. So assume $m_u(S+h)\le V_u$. In $(Q,F,S+h,U)$ only $s$ can now object, giving a new witness $d\in S$, possibly $x$. Put $C=S-d+h$. By \eqref{eq:own},
\begin{equation}\label{eq:gap}
 v_s(C)>v_s(Q)>V_s,\qquad
 v_s(y)\ge v_s(h)>v_s(a)+v_s(Q)-V_s .
\end{equation}

\emph{Second addition.}
Try $(Q+y,F,S+h,U)$. Agent $s$ values $Q+y$ above $S+h$. The only new risk is $Q+y$. Test it for $e$ at $v_e(F)$ and for $t,u$ at their \emph{old} thresholds. Any violating deletion $b$ is a new good in $Q$, since $e,t,u$ each value $Q$ at most at their respective thresholds and \eqref{eq:boundary} applies.

\begin{enumerate}
\item If $v_e(Q-b+y)>v_e(F)$, let $e$ alone replace $b$ by $a$ in $Q$. This improves $e$. Agents $t,u$ do not envy $Q$ and use Lemma~\ref{lem:loss}. For $s$, deleting $a$ uses old fairness. Deleting any other $f$ uses
$v_s(b)+v_s(f)\ge v_s(y)>v_s(a)+v_s(Q)-V_s$ by \eqref{eq:gap}.
\item Otherwise, if $v_t(Q-b+y)>V_t$, put $G=Q-b+y$ and use $(C,F,G,U)$. The first three improve. For ordinary observers $m(C)\le v(S)$ and $m(G)\le v(Q)$. Agent $s$ receives more than $Q$ and $u$ does not envy $Q$. For $e$, the first test bounds $v_e(G)$ and the first addition bounds $v_e(C)$.
\item Otherwise, if $v_u(Q-b+y)>V_u$ for some $b\in Q\cap L$, use this witness to form $G$ and use $(C,F,D,G)$. Agents $s,e,u$ improve. The preceding test failed for every deletion, so $v_t(G)\le V_t$ even for the witness chosen by $u$. Both $G,F$ miss $x$, so \eqref{eq:delta} protects $t$ against them. Also $m_t(C)\le v_t(S)<v_t(D)$. The other comparisons follow as above.
\end{enumerate}
If no test fires, the two additions work directly. Witnesses for different observers need not coincide. All branches contradict maximality, proving Theorem~\ref{thm:c1}.\hfill$\square$

\clearpage

\section{Conclusion}\label{sec:end}
Assembling goods into kits changes what counts as a feasible allocation. It does not change what an observer may remove when comparing bundles. Our result accommodates both requirements for four agents when three agents have bounded value differences among the arrivals. No common ranking of these arrivals is needed, and their number is unrestricted.

The exceptional agent has a particular role. Leaving goods unassigned cannot improve her best attainable utility within the class of fair allocations that preserve the initial kits. This follows from the choice of a partial allocation before any exchanges are made. Proposition~\ref{prop:trade} shows that even the best individually rational extension may give the designated agent only a vanishing fraction of this maximum. Whether all four starting utilities can always be protected under the same value condition remains unresolved by our argument.

The first group size at which our combined criterion can fail is five. Consider five arrivals with a connected conflict graph and two agents who each value one arrival above two others combined. The connected graph rules out a common ordered split, and two violating agents preclude our loss bound for three agents. This describes a specific test for a different extension argument. It does not imply that such an instance lacks a fair extension.

\clearpage
\appendix

\section{Two shortcuts and their limits}\label{app:compression}
\paragraph{Compressing old bundles.}
Use the five-good arrival matrix of Section~\ref{sec:trade}. The initial bundles are $A=\{a,b\}$ and three singleton bundles $B,C,D$, in that order. Agent 1 values each item in $A$ at 60 and all other original goods at 10. Everyone else values each original good at 10. This initial allocation is \efx{} and \eqref{eq:boundary} holds. Apply Proposition~\ref{prop:lift} with a common bonus of 200. Consider
\[
 (B+x_5,\quad A,\quad C+x_2+x_3,\quad D+x_1+x_4).
\]
Subtracting the common bonus, own values are $(19,20,23,22)$. Against targets with attachments the largest residuals after removing an arrival from another bundle are $(18,19,18,14)$ respectively. Compressed core deletions are automatic. In the expansion agent 1 sees 60 after deleting one old item from $A$, exceeding 19. Thus even forcing one core per recipient does not make arbitrary lifting valid.

\paragraph{Grouping arrivals.}
Give each agent one original good worth 50 to everyone. Five arrivals are each worth 1 to everyone. Group them into a single item worth 5 and give it to one agent. This is an IR extension in the grouped problem. Unpacking it leaves a residual of 54 after one arrival is removed, above the other agents' 50. The example refutes automatic unpacking, not every possible choice of grouping and redistribution.

\section*{Research process and use of AI}
Yan Pei selected the research topic, directed the investigation toward the extension problem, and requested checks of correctness and overlap with prior results. OpenAI's ChatGPT generated much of the mathematical content, including candidate statements, proof arguments, examples and verification code. It also assisted with literature searches and generated most of the manuscript text.

The contributor understands the main statements and proof strategy but has not independently reconstructed every proof branch. AI-assisted checks of examples and local implications do not establish the general theorem. The proof in Sections~\ref{sec:common} and~\ref{sec:proofone} is a mathematical argument and has not been formally verified in its entirety.


\begin{thebibliography}{99}\raggedright\small\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}\setlength{\parsep}{0pt}
\bibitem{R01} AFTD. \emph{Extension of Complete EFX Allocations by Two Universally Small Goods with Arbitrary Internal Ranking While Preserving Bundles}. \href{https://rainwangphy.github.io/aftd-platform/blog/2026-11-01-op-7/}{Technical note OP-7}, 2026.
\bibitem{R06} Ben Berger, Avi Cohen, Michal Feldman, and Amos Fiat. \emph{(Almost Full) EFX Exists for Four Agents (and Beyond)}. \href{https://arxiv.org/abs/2102.10654}{arXiv:2102.10654}, 2021.
\bibitem{Bu} Xiaolin Bu, Wentao He, Jiarong Jin, and Biaoshuai Tao. \emph{EFX Allocations Exist for Four Agents with Additive Goods}. \href{https://arxiv.org/abs/2612.45371}{arXiv:2612.45371}, 2026.
\bibitem{CK} Ioannis Caragiannis, David Kurokawa, Herv\'e Moulin, Ariel D. Procaccia, Nisarg Shah, and Junxing Wang. \emph{The Unreasonable Fairness of Maximum Nash Welfare}. \href{https://doi.org/10.1145/3355902}{ACM Transactions on Economics and Computation}, 2019.
\bibitem{CGM} Bhaskar Ray Chaudhury, Jugal Garg, and Kurt Mehlhorn. \emph{EFX Exists for Three Agents}. \href{https://arxiv.org/abs/2002.05119}{arXiv:2002.05119}, 2020.
\bibitem{R03} Yaqiao Li. \emph{EFX Exists for Four Agents Along a Cycle or at Most Ten Goods}. \href{https://arxiv.org/abs/2612.36871}{arXiv:2612.36871}, 2026.
\bibitem{LiY} Yunpeng Li. \emph{Extending EFX Allocations by Four Universally Small Goods}. \href{https://hexagonmath.org/2612.11073v1}{Hexagon 2612.11073v1}, 2026.
\bibitem{LMMS} Richard J. Lipton, Evangelos Markakis, Elchanan Mossel, and Amin Saberi. \emph{On Approximately Fair Allocations of Indivisible Goods}. \href{https://doi.org/10.1145/988772.988792}{ACM Conference on Electronic Commerce}, 2004.
\bibitem{Nara} Nara3544. \emph{Four-Agent \efx: A Weak-Order Bottom Layer with One Free Observer}. \href{https://github.com/Nara3544/efx-four-agents-ten-goods/blob/23d62ec14b24c944cd5ac5bab038f9ee4cdbd84b/bottom-layer/README.md}{Research note and verification materials}, 2026.
\bibitem{PR} Benjamin Plaut and Tim Roughgarden. \emph{Almost Envy-Freeness with General Valuations}. \href{https://arxiv.org/abs/1707.04769}{arXiv:1707.04769}, 2017.
\bibitem{R05} Vishwa Prakash HV, Pratik Ghosal, Prajakta Nimbhorkar, and Nithin Varma. \emph{EFX Exists for Three Types of Agents}. \href{https://arxiv.org/abs/2410.13580}{arXiv:2410.13580}, 2024.
\bibitem{Line} Solved Conjectures. \emph{Pareto-Preserving EFX Completion for Additive Goods}. \href{https://itsdavis.com/solved-conjectures/results/efx-additive-goods/}{Main result} and \href{https://itsdavis.com/solved-conjectures/results/efx-additive-goods/order/}{ordered preferences}, accessed December 2026.
\end{thebibliography}
\end{document}